\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!45!black]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Critical long-range percolation with logarithmically enhanced interactions},pdfauthor={Yan Ru Pei},pdfkeywords={long-range percolation, critical percolation, two-point function, finite-size criteria, cluster volume}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}\newcommand{\EE}{\mathbb E}\newcommand{\Z}{\mathbb Z}
\newcommand{\bc}{\beta_c}\newcommand{\norm}[1]{\lVert#1\rVert_\infty}
\newcommand{\ind}{\mathbf 1}\newcommand{\lr}{\longleftrightarrow}
\title{Critical long-range percolation with logarithmically enhanced interactions}
\author{Yan Ru Pei\\[.3em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{November 2026\quad\small\href{https://doi.org/10.5281/zenodo.24330774}{doi:10.5281/zenodo.24330774}}
\begin{document}
\maketitle
\begin{abstract}
We study independent bond percolation on the integer lattice in dimension \(d\ge1\), at the borderline decay power \(2d\). For a symmetric summable interaction bounded below by \(c\,r^{-2d}(\log(e+r))^\kappa\) at every nonzero displacement of length \(r\), with \(0<\beta_c<\infty\), we prove that the critical infinite-cluster density vanishes whenever \(\kappa>2\). At criticality the probability that two uniform sites of a cube of side \(R\) are connected anywhere in the lattice is \(O((\log R)^{1-\kappa/2})\). A dyadic summability criterion also covers the logarithmic square with an extra factor \((\log\log r)^\gamma\) for \(\gamma>2\). The proof follows vertices through successive mergers of clusters. At the bare square we prove that the probability of connecting the two sites inside an enclosing cube of side \(K\) tends to zero whenever \(K/R=o((\log R)^{2/d})\). Critical continuity at the bare square remains open.
\end{abstract}

\section{Introduction}
At what rate can long bonds join distant clusters at the percolation threshold? On \(\Z^d\), two cubes of side \(R\) separated by distance \(R\) offer order \(R^{2d}\) potential bonds. An interaction of order \(R^{-2d}\) therefore supplies order one total intensity between the cubes, independently of \(R\). The effect of a logarithmic enhancement at this power depends on how much of each cube its clusters occupy. In one dimension the inverse-square model can even have an infinite cluster at criticality \cite{an,dcgt}.

On each unordered pair of distinct sites put an independent bond with open probability \(1-\exp(-\beta J(y-x))\), where \(J\) is nonnegative, symmetric and summable. Write \(\theta(\beta)=\PP_\beta(0\lr\infty)\) and \(\bc=\inf\{\beta:\theta(\beta)>0\}\), and assume \(0<\bc<\infty\). For \(Q_R=\{0,\ldots,R-1\}^d\) define
\[
 \psi(R,\beta)=R^{-2d}\sum_{x,y\in Q_R}\PP_\beta(x\lr y).
\]
Equivalently, we sample two sites independently and uniformly, with replacement. Their connecting path may leave \(Q_R\). Put \(V_j=2^{dj}\), and measure displacement in the sup norm.

\begin{theorem}\label{thm:main}
Let \(d\ge1\). Suppose \(a_j>0\) is nondecreasing and
\[
 J(z)\ge a_j/V_j^2\qquad (j\ge1,\ 0<\norm{z}<2^j).
\]
If \(\sum_{j\ge1}a_j^{-1/2}<\infty\), there is a finite constant \(C\) such that
\[
 \psi(2^n,\beta)\le C\sum_{j>n}a_j^{-1/2}
 \qquad(n\ge1,\ \bc/2\le\beta\le\bc).
\]
In particular \(\theta(\bc)=0\).
\end{theorem}

\begin{corollary}\label{cor:logs}
Write \(r=\norm{z}\). If \(J(z)\ge c\,r^{-2d}[\log(e+r)]^\kappa\) for \(z\ne0\) and \(\kappa>2\), then
\(\psi(R,\bc)\le C[\log(e+R)]^{1-\kappa/2}\) for every integer \(R\ge2\).
If instead
\[
 J(z)\ge c\,r^{-2d}[\log(e+r)]^2[\log\log(e^e+r)]^\gamma
 \qquad(z\ne0,\ \gamma>2),
\]
then \(\psi(R,\bc)\le C[\log\log(e^e+R)]^{1-\gamma/2}\). In both cases \(\theta(\bc)=0\).
\end{corollary}

Berger proved critical continuity for tails bounded below by a power \(r^{-s}\) with \(s<2d\) \cite[Theorem 2.6]{berger}. Hutchcroft obtained averaged two-point bounds in this strict power range by embedding hierarchical interactions in the Euclidean lattice \cite[Theorem 1.1]{hutchhier}. A logarithmic enhancement of \(r^{-2d}\) need not dominate any of these powers. From the opposite side, a fast-tail criterion in dimensions \(d\ge2\) requires \(\liminf_{R\to\infty}R^d\sum_{\norm z>R}J(z)=0\) under additional lattice symmetries \cite{pei}. On the hierarchical lattice itself, B\"aumler and Hutchcroft prove continuity for kernels asymptotically larger than \(r^{-2d}\log\log r\) \cite[Theorem 1.1]{bh}. Their discussion of Euclidean percolation motivates the question here. An embedded submodel has its own critical parameter, so its critical density gives no direct estimate on \(\theta(\bc)\) for the full lattice.

Our proof reserves independent edges at each scale of a dyadic subdivision, while keeping all remaining edges available to form paths anywhere in the lattice. Consider one vertex of a sampled pair. Whenever its current cluster occupies enough sites of its block, we mark the vertex. At the next scale the reserved edges bring nearly all marked mass into a single component. Below criticality finite susceptibility forces the fraction in this surviving component to vanish as the terminal block grows. Carrying the mass forward therefore bounds the probability that a vertex is \emph{ever} marked. For vertices that escape marking we examine the first bond that connects the sampled pair. When the first joining bond appears in a given block, both of its incident clusters must still be small in the parent block if the sampled vertex is to escape marking. This restriction gives the second-moment estimate that produces the exponent \(1/2\) in Theorem~\ref{thm:main}.

For the bare logarithmic square the resulting sum is harmonic. There is still a finite-volume statement at this endpoint. At \(\beta=\bc\), under the lower bound \(J(z)\ge c\,r^{-2d}[\log(e+r)]^\kappa\) with any \(\kappa>0\), the component of a uniformly chosen vertex formed inside \(Q_R\) has size bounded in probability on the scale \(R^d/[\log(e+R)]^\kappa\). In particular, at \(\kappa=2\), two uniform sites of \(Q_R\) have vanishing probability of connecting inside an enclosing cube of side \(K\) whenever \(K/R=o((\log R)^{2/d})\). Section~\ref{sec:detours} identifies the additional control on paths leaving such cubes that would extend continuity to the bare square.

For heavier enhancements an independent estimate improves the rate. When \(\kappa>10\), Appendix~\ref{app:sixth} gives \(\psi(R,\bc)\le C[\log(e+R)]^{6-\kappa}\).

\section{Connections on the full lattice}\label{sec:full}
We prove Theorem~\ref{thm:main} below \(\bc\). The susceptibility
\(\chi(\beta)=\EE_\beta|C(0)|\) is then finite by sharpness \cite[Theorem 1.1]{sharp}. It will enter only in terms that vanish before we pass to criticality.

\subsection{Independent edges in nested cubes}
Fix \(n\ge1\), write \(N=2^d\), and choose \(1<L<N\). Set
\(b_{n+1}=a_{n+1}\), and for \(j>n+1\) let \(b_j=\min(a_j,Lb_{j-1})\).
Then \(b_j\le b_{j+1}\le Lb_j\), and
\[
 b_j^{-1/2}=\max_{n<i\le j}L^{-(j-i)/2}a_i^{-1/2},\qquad
 \sum_{j>n}b_j^{-1/2}\le(1-L^{-1/2})^{-1}\sum_{j>n}a_j^{-1/2}.
\]
Fix a terminal level \(M\ge n+3\) and subdivide \(B_M=Q_{2^M}\) repeatedly into \(N\) equal children. For every level-\(j\) block in this subdivision, \(n<j\le M\), reserve an independent Poisson process on \([0,1]\) for each unordered pair in the block, at rate
\[
 \lambda_j=\beta(1-L/N^2)b_j/V_j^2 .
\]
Its points open that pair. If \(i\) is the first level above \(n\) with \(2^i>\norm{z}\), the total rate reserved on any pair at displacement \(z\) is at most
\(\beta(1-L/N^2)(b_i/V_i^2)\sum_{h\ge0}(L/N^2)^h\le\beta J(z)\).
On each pair in the entire lattice put an independent residual process at the difference of these rates. Opening all processes recovers the original product law, including all bonds outside \(B_M\). This finite subdivision follows the Euclidean hierarchical decomposition of \cite[Section 2]{hutchhier}. Reserving a layer on \emph{all} pairs of the parent lets the same layer also join pieces within a single child.

For a block \(B\) let \(\eta_B\) be the full graph with only the layers of its strict ancestors erased. Siblings have the same graph. Passing from any child to its parent adds exactly the parent's layer. In particular the components of \(\eta_B\) may travel outside \(B\). Set
\[
 t_j=\lambda_j^{-1/2},\quad e_j=t_j/V_j\quad(j>n),\qquad
 t_n=t_{n+1}/N,\quad e_n=e_{n+1}.
\]
At adjacent levels the ratios of the \(t_j\), and those of the \(e_j\), are bounded above and below by positive constants depending only on \(N,L\). Also \(\sum_{j\ge n}e_j\le C\sum_{j>n}a_j^{-1/2}\), uniformly for \(\bc/2\le\beta<\bc\).

Choose \(D\) uniformly among the level-\(n\) descendants of \(B_M\), independently of every bond, and sample \(x,y\) independently and uniformly in \(D\). Write \(B_j\) for the ancestor of \(D\) at level \(j\). Conditional on the identity of \(B_j\), each sampled site is uniform in \(B_j\) and independent of the graphs, since every descendant has the same volume. The sites can be dependent after averaging over \(D\). Translation invariance gives \(\PP(x\lr y)=\psi(2^n,\beta)\) in the full graph for every \(M\).

\subsection{Mass joined by one layer}
Edges between pieces arrive at a rate proportional to the product of their sizes, as in hierarchical cluster coalescence \cite[Section 2]{coalescent}. We need an additive estimate on the mass left behind.

\begin{lemma}\label{lem:merge}
Let disjoint sets of sizes \(w_i\ge q>0\) be internally connected in a background graph. Add independent Poisson edges of rate \(\lambda>0\) between every pair of sites in their union. If \(W=\sum_iw_i\), the expected weight outside a largest resulting component, counting only these sites, is at most \(C/(\lambda q)\) for a universal \(C\).
\end{lemma}
\begin{proof}
Ignore any old connections between distinct sets. Write \(Z\) for the weight outside the largest component in the resulting graph of sets. If \(Z\ge s\) with \(0<s\le W/2\), some union of components has weight in \([s/2,W-s/2]\). A component of size at least \(s/2\) already works, or we add smaller components until reaching \(s/2\). Every edge across that cut is absent. There are at most \(2^{W/q}\) cuts, so
\[
 \PP(Z\ge s)\le\exp\{(\log2)W/q-\lambda sW/4\}.
\]
If \(W\le16/(\lambda q)\) the result follows at once. Otherwise put \(s_0=8/(\lambda q)<W/2\). Integrate the bound \(e^{-\lambda sW/8}\) between \(s_0\) and \(W/2\). The contribution above \(W/2\) is at most \(W e^{-\lambda W^2/16}\). Thus \(\EE Z\le s_0+8/(\lambda W)+W e^{-\lambda W^2/16}\le C/(\lambda q)\), using \(q\le W\) in the nonempty case.
\end{proof}

\subsection{Vertices that enter a large component}
A vertex of a level-\(j\) block \(B\) is marked there if its \(\eta_B\)-component contains at least \(t_j\) sites of \(B\). We bound the probability that \(x\) receives a mark at any level from \(n\) to \(M-1\).

Start with an empty tracked set in each level-\(n\) block. Given one tracked set in each child of a parent \(P\), all its vertices in one component of the child graph, collect from each child every distinct cluster intersection with that child of size at least \(t_j\). These pieces are disjoint even when they belong to the same ambient cluster. All new marks are collected. A child whose tracked component is too small discards at most \(t_j\) previously tracked sites. Reveal the parent layer and retain the sites of the collected pieces in a largest joined component, with ties settled deterministically. This defines the tracked set in \(P\).

Let \(H(P)\) count vertices marked strictly below \(P\) in their own descendant chains and absent from its tracked set. The construction and Lemma~\ref{lem:merge} give
\[
 \EE H(P)\le\sum_{B\text{ child of }P}\EE H(B)+Nt_j+C/(\lambda_{j+1}t_j).
\]
All observations used for collection omit the parent layer and its strict ancestors, so the lemma applies conditionally on them. Dividing the new charge by \(V_{j+1}\) bounds it by \(Ce_j\), including at \(j=n\). At the terminal level let \(X\) be the maximum number of sites of \(B_M\) in one full-graph component. Pointwise \(X^2\) is at most the sum of the squared intersection sizes. The expected sum is \(\sum_{u,v\in B_M}\PP_\beta(u\lr v)\le V_M\chi(\beta)\). Since \(x\) is marginally uniform in \(B_M\), iteration yields
\begin{equation}\label{eq:mark}
 \PP(x\text{ is marked at some }n\le j<M)
 \le C\sum_{j=n}^{M-1}e_j+\sqrt{\chi(\beta)/V_M}.
\end{equation}
A previously marked vertex can be counted as lost even if it appears in a later component. The inequality only needs an upper bound on the number missing at the end.

\subsection{The first bond joining the sampled pair}
Fix \(n<m\le M-2\), write \(P=B_m\), \(P'=B_{m+1}\), and open the clocks of \(P\) in time order. Let \(k_z(s)\) count the sites in \(P\) belonging to the component of \(z\) after opening up to time \(s\). Write \(k'_z\) for its mass in \(P'\) in \(\eta_{P'}\), with both layers fully opened. For either marginal \(z=x,y\), and all \(q>0\), we have
\begin{equation}\label{eq:joint}
 \PP(k_z(s)\ge q,\ k'_z<t_{m+1}\mid P)
 \le \frac{t_{m+1}+C/(\lambda_{m+1}q)}{V_m}
 \le C\!\left(e_m+\frac{e_m^2}{q/V_m}\right).
\end{equation}
Indeed, collect the intersections of mass at least \(q\) from the current graph in \(P\). The layer of \(P'\), independent of that graph, joins all but an expected \(C/(\lambda_{m+1}q)\) sites into one component. If its mass reaches \(t_{m+1}\), none of its captured sites are counted on the left. Otherwise it contributes at most \(t_{m+1}\) sites. Opening the remaining clocks only enlarges components. Averaging over the uniform site in \(P\) proves \eqref{eq:joint}.

Suppose \(x,y\) first become connected at level \(m\), with \(x\) unmarked throughout \(n,\ldots,M-1\). There is a unique clock at which their distinct components join. Both pre-merger masses in \(P\) are less than \(t_m\), and both roots belong to a terminal component in \(P'\) smaller than \(t_{m+1}\). At time \(s\) the number of unordered pairs that could join the two distinct components is the product of their masses in \(P\). By Poisson insertion, the probability of the event is bounded by the integral over \(0\le s\le1\) of
\[
 \lambda_m\,\EE\left[(k_x(s)\wedge t_m)(k_y(s)\wedge t_m)
     \ind_{\{k'_x<t_{m+1}\}}\ind_{\{k'_y<t_{m+1}\}}\right].
\]
To see the direction of the bound, insert a candidate clock into the ordinary clock process on a fixed pair. Insertion leaves the components just before \(s\) unchanged. Deleting the inserted clock from the terminal graph can only decrease both terminal masses. Thus the event with the inserted clock implies both terminal restrictions evaluated in the ordinary graph. The insertion identity follows on conditioning on the Poisson count of each of the finitely many processes in \(P\) and using the uniform distribution of its times.

By \(2ab\le a^2+b^2\) it suffices to bound either marginal second moment. Integrating \eqref{eq:joint} with \(u=q/V_m\) gives
\[
 V_m^{-2}\EE\big[(k_z(s)\wedge t_m)^2\ind_{\{k'_z<t_{m+1}\}}\big]
 \le C\int_0^{e_m}2u(e_m+e_m^2/u)\,du\le C'e_m^3 .
\]
As \(\lambda_m V_m^2=e_m^{-2}\), the whole level costs \(Ce_m\). This is where using the next-block condition for both endpoints removes a logarithm from the moment estimate.

\subsection{Removing the terminal block}
A connection already present in \(\eta_D\), with \(x\) unmarked, has probability at most \(t_n/V_n=e_n\) by drawing \(y\) in \(D\). For each of the last two levels \(j=M-1,M\) we can drop the marking conditions. If adding this layer creates a connection, some edge in it meets the pre-layer component of \(x\). For each fixed sampled ancestor and root, the expected size of this component is at most \(\chi(\beta)\), by domination by the full graph. Its independent layer supplies at most \(\lambda_jV_j\) expected incident clocks per site. Summing the first-connection events and \eqref{eq:mark} yields
\[
 \psi(2^n,\beta)\le C\sum_{j=n}^{M-1}e_j+
 \sqrt{\chi(\beta)/V_M}+\chi(\beta)(\lambda_{M-1}V_{M-1}+\lambda_MV_M).
\]
For fixed \(n,\beta<\bc\), we have \(b_j\le a_{n+1}L^{j-n-1}\) and \(L<N\), so the last two terms vanish as \(M\to\infty\). The remaining upper bound is uniform in \(\beta\in[\bc/2,\bc)\). Under the usual monotone coupling each finite open path at \(\bc\) is open below \(\bc\) almost surely. Thus the two-point bounds pass to \(\bc\). Uniqueness of the infinite cluster for these irreducible translation-invariant independent bonds \cite[Theorem 1.3]{berger} and positive association give \(\theta(\bc)^2\le\psi(2^n,\bc)\). The tail of the series tends to zero. This proves Theorem~\ref{thm:main}.

For Corollary~\ref{cor:logs}, the dyadic lower envelope can be taken proportional to \((1+j)^\kappa\), or to \((1+j)^2[\log(e+j)]^\gamma\), respectively. Indeed, writing \(u=2^j/r\ge1\), the ratios of each logarithm at \(2^j\) and \(r\) are bounded by \(1+\log u\), whereas the power contributes \(u^{2d}\). Summation of the two tails gives the asserted rates. An arbitrary integer side \(R\) fits into the next larger dyadic cube with volume ratio at most \(2^d\), which changes the pair average bound by at most \(2^{2d}\).
\section{The largest cluster inside a cube}

Consider independent bond percolation on \(\Z^d\), with
\(\{x,y\}\) open with probability \(1-\exp[-\beta J(x-y)]\).
Write \(\norm{x}\) for the supremum norm. For a translate \(Q\) of
\(\{0,\ldots,R-1\}^d\), let \(X_Q\) denote the size of the largest
connected component of the open graph induced by \(Q\).

\begin{theorem}\label{thm:internal}
Let \(d\ge1\), and let \(J\) be nonnegative, symmetric and summable,
with \(0<\bc<\infty\). Suppose that for some \(c,\kappa>0\),
\[
 J(z)\ge c\,\norm{z}^{-2d}\log(e+\norm{z})^\kappa
 \qquad(z\in\Z^d\setminus\{0\}).
\]
Put \(v_R=R^d/\log(e+R)^{\kappa/2}\). There exists
\(C=C(c,d,\kappa,\bc)<\infty\) such that for every integer \(R\ge2\),
every cube \(Q\) of side \(R\), and every \(0\le\beta\le\bc\),
\[
 \EE_\beta X_Q\le C v_R,
 \qquad
 \PP_\beta(X_Q\ge C u v_R)\le e^{-u}\quad(u\ge1).
\]
\end{theorem}

Contracting a large internal component in each of a family of disjoint
cubes gives a mixed site-bond comparison. Berger used this construction
in the proof of \cite[Theorem~2.6]{berger} for power-law exponents
strictly below \(2d\). At the endpoint the comparison needed in dimension
one has inverse-square bonds. We give the site-diluted version of the
overlapping-interval argument of Duminil-Copin, Garban and Tassion
\cite[Lemma~2]{dcgt}.

\begin{lemma}\label{lem:coarse}
For each \(d\ge1\) there are \(q_0\in(0,1)\) and \(A_0<\infty\)
such that the following model on \(\Z^d\) percolates. Sites are retained
independently with probability \(q_0\). Independently of the sites,
assign each pair \(\{i,j\}\) an independent open bond with probability
\(1-\exp[-A_0/\norm{i-j}^{2d}]\), and keep the bonds whose two endpoints
are retained.
\end{lemma}

\begin{proof}
For \(d\ge2\), work in a coordinate plane. To each vertex assign its two
nearest-neighbor bonds in the positive coordinate directions. The events
that a vertex is retained and its two assigned bonds are open are
independent across vertices. Choose \(q_0\) and \(A_0\) so that their
common probability \(q_0(1-e^{-A_0})^2\) exceeds the square-lattice
site threshold. Adjacent vertices satisfying these events are connected
by their common bond.

For \(d=1\), fix \(b>1\) and \(\theta_*\in(3/4,1)\) with
\(b\theta_*^2>1\). Give the bonds of length \(r\ge2\) intensity \(b/r^2\)
and the nearest-neighbor bonds intensity \(\lambda\), with independent
sites of density \(q\). An interval
\(B_K^j=[(j-1)K,(j+1)K)\cap\Z\) is good at density \(\theta\) if it
contains an internally connected set of at least \(2K\theta\) retained
vertices. Write \(u(K,\theta)\) for its probability of being bad. We
claim that for some integer \(D=D(b,\theta_*)\), all \(K\ge2\), all
integers \(C\ge D\), and \(\theta_*\le\theta\le1\),
\begin{equation}\label{eq:coarse-interval-recursion}
 u(CK,\theta-D/C)
 \le \tfrac1{100}u(K,\theta)+2C^2u(K,\theta)^2 .
\end{equation}

Use the \(2C-1\) intervals \(B_K^j\) contained in \(B_{CK}^0\).
The large components of two consecutive good intervals intersect since
together their sizes exceed the \(3K\) vertices in the union. If all
intervals are good, these components contain at least \(2CK\theta\)
vertices in total, by counting on the \(C\) disjoint intervals in the
alternating partition. Two disjoint intervals are simultaneously bad
with probability \(u(K,\theta)^2\), since their internal variables,
including their site marks, are disjoint. A union bound over pairs gives
the quadratic term in \eqref{eq:coarse-interval-recursion}.

It remains to consider a bad interval with index \(i\) such that all
intervals with \(|j-i|\ge2\) are good. Call this event \(E_i\), and put
\(t=C-|i|\). Take the union of the large components on each side, over
\(j\le i-2\) and \(j\ge i+2\), respectively. On either side, a chain
of \(n\) good intervals gives a single connected set of at least
\(K\theta n\) vertices by counting alternating intervals. If \(t<D\),
the longer chain has \(2C-t-2\) intervals, so its union already
contains at least \(2CK(\theta-D/C)\) vertices for \(D\ge2\).
If \(t\ge D\), both chains are nonempty and together have \(2C-4\)
intervals. A single bond joining their unions therefore suffices.

Expose all site marks and all bonds internal to the fine intervals.
This determines \(E_i\) and both unions. The two unions are separated
by more than \(2K\), so every bond between them retains its independent
original law. List their vertices \(x_1>x_2>\cdots\) on the left and
\(y_1<y_2<\cdots\) on the right, starting at the gap. Put
\(m=\lfloor Kt/4\rfloor\). Each chain has at least \(t-2\) intervals.
For \(a\le m\), take \(\ell=\lceil a/(2K\theta)\rceil\) disjoint
alternating intervals on a side, starting at the gap. They fit once
\(D\) is sufficiently large, since \(2\ell-1\le t-2\). They cover
\(2K\ell\) consecutive positions and contain at least \(a\) vertices
of the corresponding union. Thus
\[
 x_a\ge iK-K-2K\lceil a/(2K\theta)\rceil,\qquad
 y_a\le iK+K+2K\lceil a/(2K\theta)\rceil .
\]
In particular \(\theta(y_j-x_a)\le6K+a+j\) for \(a,j\le m\).
With \(h=6K+2\), comparison with the integral over the unit squares
gives
\[
 \sum_{a,j=1}^{m}\frac1{(6K+a+j)^2}
 \ge \int_0^m\int_0^m\frac{dx\,dy}{(h+x+y)^2}
 =\log\frac{(h+m)^2}{h(h+2m)}
 \ge \log t-\log B
\]
for an absolute \(B\), since \(m/h\) is bounded below by a positive
constant times \(t\). Conditional on the exposed variables on \(E_i\),
the probability of no joining bond is consequently at most
\((B/t)^{b\theta^2}\). Choose \(D>B\) large enough that
\(2\sum_{t\ge D}(B/t)^{b\theta_*^2}\le1/100\). There are at most two
indices with a given \(t\), and \(\PP(E_i)\le u(K,\theta)\).
This proves \eqref{eq:coarse-interval-recursion}.

To iterate, fix \(\theta_1\in(\theta_*,1)\), take integers
\(C_n=C_1n^2\), and set \(K_1=C_1\),
\(K_{n+1}=C_{n+1}K_n\), and
\(\theta_{n+1}=\theta_n-D/C_{n+1}\). Choose \(C_1\ge D\) large
enough that \(\inf_n\theta_n\ge\theta_*\). At this fixed starting
scale, choose \(q=q_0<1\) close enough to one and \(\lambda\) large
enough that the probability of a missing site or a closed
nearest-neighbor bond in \(B_{K_1}^0\) is at most \(10^{-3}C_1^{-2}\).
For \(z_n=C_n^2u(K_n,\theta_n)\), the recursion and
\(C_{n+1}/C_n\le4\) give \(z_{n+1}\le0.16z_n+512z_n^2\).
Thus \(z_n\le10^{-3}\) at every scale. With probability at least \(1/2\)
there is a component of size at least \(2K_n\theta_*\) in \(B_{K_n}^0\).
A uniformly sampled vertex in the interval belongs to such a component
with probability at least \(\theta_*/2\). By stationarity, the full
cluster of the origin has size at least \(2K_n\theta_*\) with at least
this probability for every \(n\). Sending \(n\) to infinity proves
percolation. Taking \(A_0=\max\{b,\lambda\}\) gives the claimed model
by monotonicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:internal}]
Tile \(\Z^d\) by disjoint translates \(Q_i\) of \(Q\), indexed by
\(i\in\Z^d\). In each cube select one largest internal component,
breaking ties deterministically from the internal configuration. Call
a cube good when its chosen component has size at least \(s\).
The good-cube indicators are independent and identically distributed.
After exposing all internal bonds, connections between chosen components
in distinct cube pairs depend on disjoint sets of fresh bonds.

For \(k=\norm{i-j}\ge1\), distances between vertices of \(Q_i\) and
\(Q_j\) are at most \(2Rk\). Uniformly for \(1\le r\le2Rk\),
\[
 r^{-2d}\log(e+r)^\kappa
 \ge c_1(Rk)^{-2d}\log(e+R)^\kappa ,
\]
where \(c_1>0\) depends only on \(d,\kappa\). For \(r\ge R\) this follows
by bounding the two factors separately. For \(r<R\), use
\(\log(e+R)/\log(e+r)\le1+\log(R/r)\) and
\(\sup_{a\ge1}a^{-2d}(1+\log a)^\kappa<\infty\).
Consequently, for \(\beta\ge\bc/2\) the conditional probability of at
least one open bond between the components of two good cubes is at least
\[
 1-\exp\!\left[-\frac{c c_1\bc}{2k^{2d}}
                      \frac{s^2\log(e+R)^\kappa}{R^{2d}}\right].
\]
Choose \(s=\lceil L v_R\rceil\), with \(L\) large enough that the
coefficient of \(k^{-2d}\) in this intensity is at least \(A_0\)
from Lemma~\ref{lem:coarse}.

Suppose \(\PP_{\bc}(X_Q\ge s)>q_0\). The event depends on finitely
many bonds, so the same strict inequality holds at some
\(\beta\in[\bc/2,\bc)\). At this \(\beta\), thin the good cubes
independently to density \(q_0\). Conditional on the internal data,
independent uniform variables for the cube pairs couple their joining
events to bonds of probability \(1-\exp[-A_0/k^{2d}]\). This embeds the
percolating comparison model into the original open graph, contradicting
\(\beta<\bc\). Hence
\(\PP_{\bc}(X_Q<s)\ge1-q_0\).

Apply Hutchcroft's universal tightness theorem
\cite[Theorem~2.2]{hutchvolume} to the induced graph on \(Q\), taking
the finite set in that theorem to be its entire vertex set. For
\(M=\min\{n\in\mathbb N:\PP_{\bc}(X_Q\ge n)\le e^{-1}\}\), it gives
\[
 \PP_{\bc}(X_Q<\varepsilon M)\le27\varepsilon
 \quad(0<\varepsilon\le1),\qquad
 \PP_{\bc}(X_Q\ge aM)\le e^{-a/9}\quad(a\ge1),
 \qquad \EE_{\bc}X_Q\le10M.
\]
If \(M>s\), use \(\varepsilon=s/M\) to obtain
\(M\le27s/(1-q_0)\). The bound also holds for \(M\le s\).
Since \(\inf_{R\ge2}v_R>0\), the rounding in \(s\) is absorbed into
the constant. The two asserted bounds follow at \(\bc\), and the
monotone coupling of the bond configurations gives them for every
\(\beta\le\bc\).
\end{proof}

\section{How far must a connecting path travel?}\label{sec:detours}
Write \(C_Q(x)\) for the component of \(x\) in the graph induced by \(Q\). The previous theorem bounds the maximum over sites. B\"aumler and Hutchcroft \cite[Lemma 3.1, equations (9)--(14)]{bh} collect components at the reciprocal exit-intensity scale and join mass across children of a hierarchical block. Here we use separated Euclidean cubes. A uniform site admits a smaller scale because a positive density in large components would offer many independent bonds between two copies of the box.

\begin{proposition}\label{prop:root}
Under the hypotheses of Theorem~\ref{thm:internal}, let \(U_R\) be a uniform site of \(Q_R\), independent of the bonds. The family
\[
 \frac{[\log(e+R)]^\kappa}{R^d}\,|C_{Q_R}(U_R)|
 \qquad(R\ge2,\ 0\le\beta\le\bc)
\]
is tight. If a cube \(Q\) of side \(R\) lies inside a deterministic cube \(Q'\) of side \(K\), and \(x,y\) are independent uniform sites of \(Q\), then
\[
 \sup_{\beta\le\bc}\PP_\beta(x\lr y\text{ in }Q')\longrightarrow0
 \quad\text{as }R\to\infty,\qquad K/R=o((\log R)^{\kappa/d}).
\]
\end{proposition}
\begin{proof}
By monotonicity it suffices to work at \(\bc\). Write \(V=R^d\) and \(a=[\log(e+R)]^\kappa\). Consider two cubes \(Q_R\) and \(2Re_1+Q_R\) inside \(Q_{4R}\). Each pair between the cubes has bond intensity at least \(b a/V^2\) for a fixed \(b>0\). In each cube take every internal component of size at least \(AV/a\), and denote their total mass divided by \(V\) by \(Y\). The probability that a uniform site belongs to a selected component is \(\EE Y\). If \(\EE Y\ge\delta\) for \(0<\delta<1\), then \(\PP(Y\ge\delta/2)\ge\delta/2\). Independence gives probability at least \(\delta^2/4\) that the selected mass in \emph{each} cube is at least \(\delta V/2\).

On this event expose only the bonds between selected pieces in different cubes. If every joined component has mass less than \(\delta V/8\), add components until their union first reaches \(\delta V/8\). This union has mass less than \(\delta V/4\), leaving at least \(\delta V/4\) selected vertices on its complement in each cube. Thus its cut has at least \(\delta^2 V^2/32\) possible cross-cube bonds, all closed. The two cubes together contain at most \(2a/A\) selected pieces. We use the usual union bound over balanced cuts in sprinkling arguments, as in \cite[Lemma 5.3]{bh}. A union bound over cuts therefore bounds the conditional failure probability by
\[
 \exp\{a(2\log(2)/A-b\delta^2/32)\}.
\]
Choose \(A>64\log(2)/(b\delta^2)\). If \(\EE Y\ge\delta\) along arbitrarily large \(R\), then \(X_{Q_{4R}}\ge\delta V/8\) with probability bounded away from zero along those scales. This contradicts \(\EE X_{Q_{4R}}=o(V)\) from Theorem~\ref{thm:internal}. Increasing \(A\) absorbs the finitely many remaining radii, proving tightness.

For any \(x\in Q'\), the cube \(x+[-K,K]^d\) contains \(Q'\). Each of the \((2K)^d\) central sites of \(Q_{4K}\) has this centered cube contained in \(Q_{4K}\) when chosen as its center. Translation invariance gives, for all \(t>0\),
\[
 \PP_\beta(|C_{Q'}(x)|\ge t)
 \le 2^d\,\PP_\beta(|C_{Q_{4K}}(U_{4K})|\ge t).
\]
Given the graph and \(x\), the chance of connecting to \(y\) inside \(Q'\) is \(|C_{Q'}(x)\cap Q|/R^d\). Split at \(t=A(4K)^d/[\log(e+4K)]^\kappa\). Tightness makes the probability of exceeding \(t\) arbitrarily small by a fixed choice of \(A\), and \(t/R^d\to0\) under the asserted condition. This also proves the assertion for a deterministic first site \(x\in Q\).
\end{proof}

If \(\theta(\bc)>0\), the probability that independent uniform sites of \(Q_R\) connect in the full graph tends to \(\theta(\bc)^2\). Indeed the unique infinite cluster contributes the square of its empirical density, which converges in mean to \(\theta(\bc)^2\) by ergodicity. The contribution of finite clusters of size at most \(m\) is at most \(m/R^d\), and the remaining finite clusters contribute at most \(\PP_{\bc}(m<|C(0)|<\infty)\) in expectation. Thus for the enlargements in Proposition~\ref{prop:root} the probability that the two sites connect but every witness leaves \(Q'\) also tends to \(\theta(\bc)^2\).

\subsection{A localization question at the logarithmic square}
We expect continuity to persist at \(\kappa=2\). For an interaction comparable both above and below to the bare square, one can identify the missing spatial estimate by exploring the origin cluster in two ways. First reveal all bonds of length at most \(R\) in the \emph{whole} lattice. Let \(C_{\le R}(0)\) be the resulting component and \(T_R=\sum_{\norm z>R}J(z)\). If \(C_{\le R}(0)\) is finite, the conditional probability of closing all longer bonds leaving it is at least \(\exp[-\bc T_R|C_{\le R}(0)|]\). The conditional probability of percolation tends to one almost surely on \(\{0\lr\infty\}\), by martingale convergence. Hence on this event
\[
 T_R|C_{\le R}(0)|\longrightarrow\infty,\qquad
 T_R\asymp R^{-d}[\log R]^2 .
\]
Proposition~\ref{prop:root}, on the other hand, bounds the mass reachable \emph{inside} a cube on exactly the reciprocal scale. If a positive fraction of percolating roots could reach these diverging normalized masses while staying in a fixed multiple of the cube, the two estimates would contradict one another. Bounding the length of every bond in a path still allows the path to cross arbitrarily many cubes. A one-sided lower bound alone also gives no corresponding upper bound on \(T_R\).

In dimension one, revealing spatially internal bonds comes within one logarithm of this comparison. The following elementary estimate makes the loss explicit. For \(Q=Q_R\), \(U\) uniform in \(Q\), let
\(H_R=\sum_{v\in Q,w\notin Q}J(w-v)>0\). For every fixed \(\beta>0\) and \(A<\infty\),
\begin{equation}\label{eq:flux}
 \PP_\beta\big(U\lr\infty,\ |C_Q(U)|\le A|Q|/H_R\big)\longrightarrow0 .
\end{equation}
To prove this, condition on \(U\) and all internal bonds, and let \(M_R\) be the conditional probability of \(I=\{U\lr\infty\}\). Put
\(\Phi(C)=\sum_{v\in C,w\notin Q}J(w-v)\). Independence of the exterior bonds gives \(1-M_R\ge e^{-\beta\Phi(C_Q(U))}\). Moreover \(\EE(\ind_I-M_R)^2\to0\). Indeed for each fixed \(s\), the centered radius-\(s\) neighborhood lies in \(Q\) for all but an \(O_d(s/R)\) fraction of sites. At these sites the smaller field of bonds in that neighborhood approximates the percolation indicator in mean square as \(s\to\infty\), by translation invariance and martingale convergence. Conditioning on a larger field reduces the error. Thus \(\PP(I,\Phi(C_Q(U))\le h)\to0\) for each fixed \(h\). For a fixed internal configuration,
\[
 \EE_U[\Phi(C_Q(U))\ind_{\{|C_Q(U)|\le m\}}]
   =\frac1{|Q|}\sum_{C:\,|C|\le m}|C|\Phi(C)\le\frac{m H_R}{|Q|}.
\]
Use \(m=A|Q|/H_R\) and split at \(\Phi=h\). Taking the upper limit and then \(h\to\infty\) proves \eqref{eq:flux}.

For \(d=1\) and \(J(r)\asymp r^{-2}\log^2r\) at large \(r\),
\(H_R=2\sum_{r\ge1}\min(r,R)J(r)\asymp(\log R)^3\).
Thus a putative jump would force mass growing beyond \(R/(\log R)^3\) at percolating roots inside the interval, while tightness holds at \(R/(\log R)^2\). Smoothing the two ends does not remove this logarithm from the absolute boundary sum. For any finitely supported \(f\) equal to one on \(R\) consecutive integers and every \(1\le r\le R\), each residue class modulo \(r\) rises from zero to one and falls back to zero. Hence \(\sum_x|f(x+r)-f(x)|\ge2r\), and summing with weight \(J(r)\) already costs order \((\log R)^3\). An estimate on the paths realizing the mass, beyond this boundary count, would be needed for this approach.

\appendix
\section{A sixth-power bound for rapidly growing profiles}\label{app:sixth}

For a cube \(Q\subset\Z^d\) of side \(R\), let
\(\psi(R,\beta)=|Q|^{-2}\sum_{x,y\in Q}\PP_\beta(x\leftrightarrow y)\),
where the paths may use vertices outside \(Q\). Write \(D_j=2^j\),
\(V_j=D_j^d\), and \(N=2^d\).

\begin{theorem}\label{thm:sixth}
Let \(J\) be a symmetric, nonnegative, summable translation-invariant
bond kernel on \(\Z^d\), with \(0<\bc<\infty\). Suppose \(a_j>0\)
is nondecreasing, \(J(z)\ge a_j/V_j^2\) whenever \(0<\norm{z}<D_j\),
and \(\sum_{j\ge1}a_j^{-1/6}<\infty\). There is a constant
\(C=C(d,\bc)\) such that, for every \(n\ge1\) and \(0\le\beta\le\bc\),
\[
  \psi(D_n,\beta)\le C\left(\sum_{j>n}a_j^{-1/6}\right)^6 .
\]
\end{theorem}

\begin{proof}
Fix \(n\ge1\) and \(\bc/2\le\beta<\bc\). We first choose intensities
for layers of bonds at scales \(j>n\). Put \(\delta=1-1/N\) and
\[
 b_j=\delta\min_{n<i\le j}N^{j-i}a_i,\qquad
 h_j=b_j/V_j^2,\qquad S=\sum_{j>n}b_j^{-1/6}.
\]
Since \(b_{j+1}=\min(\delta a_{j+1},N b_j)\), we have
\(b_j\le b_{j+1}\le N b_j\). Taking reciprocal sixth roots in the
minimum and bounding the resulting maximum by a sum gives
\[
 S\le \frac{\delta^{-1/6}}{1-N^{-1/6}}\sum_{j>n}a_j^{-1/6}.
\]
For a displacement \(z\ne0\), let \(s\) be the first \(j>n\) with
\(\norm{z}<D_j\). Then
\(\sum_{j\ge s}h_j\le h_s/\delta\le a_s/V_s^2\le J(z)\).

\smallskip\noindent\emph{The random grid.}
Take independent vectors \(\xi_i\), uniform on \(\{0,1\}^d\), and set
\(u_j=\sum_{i=1}^j2^{i-1}\xi_i\). At level \(j\) partition
\(\Z^d\) into cubes with lower corners in \(-u_j+D_j\Z^d\).
These partitions are nested. The cube \(B_j\) containing zero has lower
corner \(-u_j\). Given the grid, reserve in each level-\(j\) cube,
\(j>n\), a fresh independent bond of opening probability
\(1-e^{-\beta h_j}\) on every unordered pair of distinct vertices.
A pair belongs to at most one cube per level. Add an independent bond
on that pair with kernel equal to \(J\) minus the sum of its reserved
kernels. By the preceding budget this kernel is nonnegative. Merging
the parallel bonds gives the original product law, since their closed
probabilities multiply to \(e^{-\beta J}\).

For a grid cube \(B\) of level at least \(n\), erase the layers of its
strict ancestors and call the resulting graph on \(\Z^d\) \(\eta_B\).
The children of a cube \(P\) all have the same graph, and adding the
independent layer of \(P\) to it gives \(\eta_P\).
In what follows \(\PP_\beta,\EE_\beta\) refer to the bonds at fixed
grid and \(\mathbf P,\mathbf E\) to the grid. In \(\eta_B\) define
\[
 X(B)=\EE_\beta\max_K |K\cap B|,\qquad
 T(B)=\EE_\beta\sum_K |K\cap B|^2,
\]
where \(K\) ranges over clusters. Write
\(\rho_j=X(B_j)/V_j\), \(\tau_j=T(B_j)/V_j^2\), and
\(\mathcal F_j=\sigma(\xi_i:i>j)\).
With the lower corner of \(B_j\) as origin, the lower corner of
\(B_r\), \(r>j\), is \(-\sum_{i=j+1}^r2^{i-1}\xi_i\).
The merged kernel of \(\eta_{B_j}\) is \(J\) minus the strict-ancestor
layers, so its law in these coordinates is \(\mathcal F_j\)-measurable,
even for paths leaving \(B_j\). Given \(\mathcal F_m\), the digits
\(\xi_{n+1},\ldots,\xi_m\) choose one uniform \(n\)-descendant in
\(B_m\). Consequently, if
\[
 g_{n,m}=\frac{1}{V_n V_m}\sum_{x\in B_n,\,y\in B_m}
                 \PP_\beta(x\leftrightarrow y\text{ in }\eta_{B_m}),
 \qquad m>n,
\]
then \(\mathbf E[g_{n,m}\mid\mathcal F_m]=\tau_m\).

Sharpness gives \(\chi(\beta)=\sum_z\PP_\beta(0\leftrightarrow z)<\infty\)
in the full graph \cite[Theorem~1.1]{sharp}. Domination by the full
graph and Jensen's inequality give, for every grid,
\begin{equation}\label{eq:sixth-chi}
 V_j\tau_j\le\chi(\beta),\qquad \rho_j^2\le\tau_j .
\end{equation}

\smallskip\noindent\emph{Two points in one child.}
Let \(B\) be a level-\(j\) child of \(P\), write
\(\lambda=\beta h_{j+1}\), \(v=\lambda^{-1/2}\), and let
\(k_x=|K_{\eta_B}(x)\cap B|\) for \(x\in B\).
Put \(U_v(B)=\sum_{x\in B}\EE_\beta(k_x\wedge v)\).
For \(x,y\in B\) in distinct clusters of \(\eta_B\), there are \(k_xk_y\)
fresh bonds between their pieces in \(B\). Conditional on \(\eta_B\),
the probability of connecting them in \(\eta_P\) is therefore at least
\(1-e^{-\lambda k_xk_y}\). For all \(x,y\), including those already
connected, this probability is at least
\((1-e^{-1})\lambda(k_x\wedge v)(k_y\wedge v)\), since
\(\lambda(k_x\wedge v)(k_y\wedge v)\le1\).
Both truncated masses are increasing functions of the child graph.
Harris's inequality and summation over ordered pairs in \(B\) give
\[
                 T(P)\ge (1-e^{-1})\lambda U_v(B)^2 .
\]
Let \(M\) be the least integer \(k\) with
\(\PP_\beta(\max_K|K\cap B|\ge k)\le e^{-1}\). Hutchcroft's
rooted estimate \cite[Theorem~2.2, (2.7)]{hutchvolume} applies to the
merged weighted graph of \(\eta_B\). It gives \(M\le eX(B)\) and
\(\PP_\beta(k_x\ge uM)\le e\,\PP_\beta(k_x\ge M)e^{-u/9}\) for
\(u\ge1\). Integrating above \(M\) and using
\(M\PP_\beta(k_x\ge M)\le\EE_\beta(k_x\wedge M)\), we obtain
\(\EE_\beta k_x\le(1+9e)\EE_\beta(k_x\wedge M)\).
As \(k_x\wedge M\le\max(1,M/v)(k_x\wedge v)\),
\[
 U_v(B)\ge \frac{T(B)}{(1+9e)\max(1,eX(B)/v)}.
\]
Take \(B=B_j\). Substituting
\(\lambda=\beta b_{j+1}/(N V_j)^2\) and dividing by \(V_{j+1}^2\)
gives a constant \(c=c(d,\bc)>0\) such that
\begin{equation}\label{eq:sixth-growth}
 \tau_{j+1}\ge c\,\frac{\tau_j^2}{\max(b_{j+1}^{-1},\rho_j^2)}
 \qquad(j\ge n).
\end{equation}

\smallskip\noindent\emph{Control of the largest cluster along the chain.}
In the common child graph of a level-\((j+1)\) cube, select one largest
cluster intersection in each child. These pieces are disjoint sets of
vertices. Choose one of largest size as anchor. A piece of size \(t\)
in a different cluster fails to join the anchor directly with
probability at most \(e^{-\lambda t^2}\). The expected missed mass per
piece is at most \((2e\lambda)^{-1/2}\). Dividing by \(V_{j+1}\) and
averaging over the uniformly chosen child gives
\[
 \mathbf E[\rho_j\mid\mathcal F_{j+1}]\le\rho_{j+1}+d_j,\qquad
 d_j=C b_{j+1}^{-1/2}.
\]
Equation~\eqref{eq:sixth-chi} implies \(\mathbf E\rho_M\to0\), so
telescoping gives \(\mathbf E\rho_j\le\sum_{i\ge j}d_i\).
Set \(w_j=b_{j+1}^{1/3}\). For any \(M\ge n\), the sequence
\[
 Y_j=w_j\rho_j+\sum_{i=n}^{j-1}w_i d_i,\qquad j=M,M-1,\ldots,n,
\]
is a nonnegative supermartingale in this order, since \(w_j\le w_{j+1}\).
Its initial mean is at most \(\sum_{i\ge n}w_i d_i=CS\).
The maximal inequality, followed by \(M\to\infty\), gives
\(\mathbf P(G_n)\ge1/2\) for a constant \(A=A(d,\bc)\), where
\[
 G_m=\bigcap_{j\ge m}\{w_j\rho_j\le AS\},\qquad m\ge n.
\]
In particular \(G_n\subseteq G_m\in\mathcal F_m\).

Set \(H_j=C_0 S^2 b_{j+1}^{-2/3}\), which decreases with \(j\).
Since \(S\ge b_{j+1}^{-1/6}\), we may take \(C_0\) so large that
on \(G_m\), \(H_j\ge c^{-1}\max(b_{j+1}^{-1},\rho_j^2)\) for \(j\ge m\).
Thus \eqref{eq:sixth-growth} gives \(x_{j+1}\ge x_j^2\) there for
\(x_j=\tau_j/H_j\). If \(x_m>1\), then \(\tau_j\ge H_j\) for all \(j\ge m\).
The one-scale lower bound, summed over the \(V_{j+1}-1\) nonzero
displacements in \(\{0,\ldots,D_{j+1}-1\}^d\), gives
\((V_{j+1}-1)b_{j+1}/V_{j+1}^2\le\sum_z J(z)\).
It follows that \(V_jH_j\) grows at least as a positive multiple of
\(S^2 V_j^{1/3}\), contradicting \eqref{eq:sixth-chi}. We conclude
that \(\tau_m\le H_m\) on \(G_m\).

\smallskip\noindent\emph{Return to full connectivity.}
For each fixed grid the labeled-bond version of
\cite[Lemma~2.10]{hutchhier} gives
\begin{equation}\label{eq:sixth-bk}
 \psi(D_n,\beta)\le\tau_n+\beta\sum_{m>n}b_m g_{n,m}^2 .
\end{equation}
Indeed, fix a finite simple open path between \(x,y\in B_n\) and choose
one open label on each edge. If the path uses any strict-ancestor
layer, take one edge in the highest such layer, that of \(B_m\), and
orient it from \(u\) to \(v\) along the path. Its label and the two
remaining path segments are disjoint witnesses for its opening and for
\(x\leftrightarrow u,\ v\leftrightarrow y\) in \(\eta_{B_m}\).
The BK inequality bounds their joint disjoint occurrence by the product
of the three probabilities. Sum over \(u,v\in B_m\) and average over
\(x,y\in B_n\). The opening probability is at most \(\beta h_m\),
and the two sums of connection probabilities give \(V_m^2g_{n,m}^2\).
If all labels of the path were retained in \(\eta_{B_n}\), its
contribution is covered by \(\tau_n\). Exhausting the countable set
of labels by finite sets justifies BK for the finite path witnesses.

Write \(Z_m=\beta b_m g_{n,m}^2\mathbf1_{G_m}\), with \(\mathbf1\)
denoting the indicator. Conditional Markov and the identity
\(\mathbf E[g_{n,m}\mid\mathcal F_m]=\tau_m\) imply
\[
 \mathbf P(Z_m>t)\le q_m t^{-1/2},\qquad
 q_m=\sqrt{\beta b_m}\,H_m,\qquad
 \sum_{m>n}q_m\le C S^2\sum_{m>n}b_{m+1}^{-1/6}\le C S^3 .
\]
For \(t>0\), separate the event that some \(Z_m>t\), then apply Markov's
inequality to \(\sum_m(Z_m\wedge t)\). Integration of the individual
tails gives \(\mathbf E(Z_m\wedge t)\le 2q_m\sqrt t\), hence
\[
 \mathbf P\left(\sum_{m>n}Z_m>t\right)\le 3t^{-1/2}\sum_{m>n}q_m .
\]
Take \(t=C_1S^6\) so this probability is less than \(1/4\).
With positive probability \(G_n\) holds and the sum is at most \(t\).
There \(\tau_n\le H_n\le C_0S^6\) and the sum of the \(Z_m\) is
the full ancestral sum in \eqref{eq:sixth-bk}. Its left-hand side is
independent of the grid by translation invariance, proving the bound.
Each connection has a finite path witness, so monotone convergence as
\(\beta\uparrow\bc\) proves the assertion at \(\bc\). Monotonicity in
\(\beta\) then gives the asserted range.
\end{proof}

For \(J(z)\ge c\,\norm{z}^{-2d}\log(e+\norm{z})^\kappa\) one may take
\(a_j=c_1 j^\kappa\). Indeed, for \(1\le r<D_j\) the ratio
\(\log(e+D_j)/\log(e+r)\) is at most \(1+\log(D_j/r)\), and
\(\sup_{u\ge1}u^{-2d}(1+\log u)^\kappa<\infty\).
For \(\kappa>6\), Theorem~\ref{thm:sixth} gives
\(\psi(R,\bc)\le C\log(e+R)^{6-\kappa}\), by enclosing a cube of
side \(R\) in a translate of the next dyadic cube and comparing their
volumes. For \(\kappa>10\) this improves the exponent \(1-\kappa/2\)
from the reciprocal-square-root sum.

\paragraph{Acknowledgment.} OpenAI Codex assisted in developing and checking the arguments and in preparing the manuscript.

\end{document}